\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-sixth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Hil}{\mathcal H}
\newcommand{\calL}{\mathcal L}
\newcommand{\calP}{\mathcal P}
\newcommand{\calV}{\mathcal V}

\newcommand{\calM}{\mathcal M}
\newcommand{\calE}{\mathcal E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\off}{\mathrm{off}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mylink}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={CGI 66 — How Large Must Matrices Be to Approximate Infinite-Dimensional Commutator Bounds?}}
\title[CGI 66 --- Finite-dimensional commutator bounds]{CGI 66 --- How Large Must Matrices Be to Approximate\\ Infinite-Dimensional Commutator Bounds?}
\begin{document}
\begin{abstract}
Let \(D=AX-XB\), where \(A,B\) are bounded positive operators on
arbitrary Hilbert spaces and \(X\) is a contraction. We fix
\(s_{k+1}(D)=1\) and maximize \(s_j((I+zA)^{-1}D(I+zB)^{-1})\)
for \(j\ge k+1\). We give finite matrix bounds with explicit
dimension, norm and relative error. For the normalized supremum
along a ray in the closed right half-plane, dimension
\(O(j/\varepsilon)\) suffices for relative error \(\varepsilon\),
uniformly in the ray. For the second singular value on the positive
real axis, a three-by-two example and a known upper bound locate the
normalized supremum within a factor of \(1.009112\). Our reduction
gives a factor of \(1.001\) using dimensions at most \(3144\) and
operator norms at most \(1000\).
The construction controls every input singular value above the
prescribed level, even when the preceding values are unbounded.
We prove the sharp asymptotic cost \(\pi/(4n)\) of an intertwining
estimate on \(n\) Krylov layers. Rational approximation gives
an additive bound for continuous functions with a finite limit
at infinity.
\end{abstract}
\maketitle

\section{The problem and the finite bounds}

Consider the second singular value on the positive real axis.
For \(D=AX-XB\) and \(Y_t=(I+tA)^{-1}D(I+tB)^{-1}\), let
\[
 C_2=\sup_{t\ge0,\ s_2(D)=1}(1+t)s_2(Y_t)
\]
over the operators in the abstract. We compare two finite lower
bounds \(L\) by the relative excess \(C_2/L-1\).
\[
\begin{array}{@{}lccr@{}}
\toprule
\text{Lower bound }L & \text{Dimensions} & \text{Cap on } \norm A,\norm B
                         & C_2/L-1\\
\midrule
\text{One example } W & 3\times2 &100 & <0.9112\%\\
\text{Finite maximum } F & \text{each at most }3144 &1000 & <0.1\%\\
\bottomrule
\end{array}
\]
For the first row take
\[
 A_0=\diag(100,3/4,0),\quad B_0=\diag(0,2),\quad
 X=\frac1{20}\begin{pmatrix}
 6&6\sqrt3\\19&-\sqrt3\\-\sqrt3&17
 \end{pmatrix}.
\]
With \(d=s_2(A_0X-XB_0)\), put \(A=A_0/d,\ B=B_0/d,\ t=d/10\).
This gives \(W=(1+t)s_2(Y_t)=1.011386493998\ldots\).
The first estimate combines this value with the uniform bound in
CGI~62 \cite[Theorem~1.3]{RC}. The second follows from the finite
reduction proved here. It bounds the error before \(F\) is computed.
Section~\ref{sec:opening} proves both comparisons. The exact value of
\(C_2\) remains open.

\subsection*{A pitfall of direct compression}
The first input singular value can be arbitrarily large. Taking
principal submatrices can even change the prescribed second value.

For example, take an \((l+1)\)-by-\((l+1)\) tridiagonal matrix
\(H\) with diagonal \(1/2\) and both adjacent diagonals \(1/4\),
where \(l\ge2\). Then \(0\le H\le I\). Put
\(X=H,\ A=B=256H^2\), so \(AX-XB=0\). The first \(l\)
coordinates give principal submatrices \(J,M\) of \(H,A\).
For the last coordinate vector \(e\) of \(\C^l\),
\[
 M=256J^2+16ee^*,\qquad MJ-JM=16(ee^*J-Jee^*).
\]
The two nonzero singular values on the right are both four.
Adjoin two copies of the scalar triple \(A=X=1,\ B=0\) and
retain them in the compression. The second singular value of
the input has increased from one to four.

\subsection{Notation and an example of the bound}
For an operator between complex Hilbert spaces use the approximation
numbers
\[
 s_i(T)=\inf_{\rank F<i}\norm{T-F}.
\]
For matrices these are the singular values in decreasing order,
with zeros appended. Throughout, \(A\ge0\) and \(B\ge0\) are
bounded operators on \(\Hil_L,\Hil_R\), respectively, and
\(X:\Hil_R\to\Hil_L\) has norm at most one. Set
\[
 D=AX-XB,\qquad Y_z=(I+zA)^{-1}D(I+zB)^{-1}
                  =g_z(A)X-Xg_z(B),\qquad g_z(x)=\frac{x}{1+zx}.
\]
We allow \(\Rea z\ge0\). Fix integers \(k\ge0,\ j\ge k+1\).
Let \(E(z)\) be the supremum of \(s_j(Y_z)\) over these data
subject to \(s_{k+1}(D)=1\). Write \(M_{N,r}(z)\) for the maximum
under the additional restrictions
\begin{equation}\label{caps}
 \dim\Hil_L,\dim\Hil_R\le N,\qquad
 \norm A,\norm B\le 1/r,\qquad 0<r\le1 .
\end{equation}
Here \(N\ge j\). Padding by zeros and compactness give a maximum.
Since each inverse is contractive and \(j\) scalar triples are
admissible,
\begin{equation}\label{scalar}
   1/|1+z|\le M_{N,r}(z)\le E(z)\le1 .
\end{equation}

For \(0\le c\le1\) write \(z_t=t(c+\ii\sqrt{1-c^2})\),
\(\lambda(t)=|1+z_t|\). Conjugate spaces give the same answers
on the reflected ray. Define
\[
 C(c)=\sup_{t\ge0}\lambda(t)E(z_t),\qquad
 C_{N,r}(c)=\sup_{t\ge0}\lambda(t)M_{N,r}(z_t).
\]
For \(k=1,\ j=2\) on the real ray, our bounds give
\begin{equation}\label{example316}
 C_{316,r}(1)\le C(1)<\tfrac{101}{100}C_{316,r}(1),
 \qquad r=\tfrac{1}{100}.
\end{equation}
Corollary~\ref{cor:316} proves this estimate using a
three-by-two example and an additive error bound. The finite optimization still has to be performed
to obtain a numerical enclosure for \(C(1)\).

\subsection{The reduction}
Take \(n\ge2\), put \(a=\pi/(2n)\), and choose a row of the
following table. The shift \(r\) may be any number in
\([r_0,1]\), and the retained factor \(\alpha\) may be any
number in \((0,\alpha_0]\).
\begin{equation}\label{table}
\begin{array}{lccc}
 \toprule
 \text{Construction}& N&r_0&\alpha_0\\ \midrule
 \text{Common space, full output}&2nj+k+1&\tan a&1\\
 \text{Common space, constant steps}&2nj+k+1&\tan(a/2)&1-\tan^2(a/2)\\
 \text{Separate spaces}&nj+k+1&\sin a&\cos a\\ \bottomrule
\end{array}
\end{equation}
The first row admits a smaller shift asymptotic to \(\pi/(4n)\)
by Theorem~\ref{thm:sharp}. Full output here refers to comparison
with the shifted parameter \(z+r\).

\begin{thm}\label{thm:main}
With the choices in \eqref{table}, one has
\begin{align}
 \alpha E(z+r)&\le M_{N,r}(z)\le E(z)
                      &&(\Rea z\ge0),\label{shifted}\\
 E(z)&\le\alpha^{-1}(1+r/|z|)^2 M_{N,r}(z)
                      &&(z\ne0,\ \Rea z\ge0),\label{pointwise}\\
 C_{N,r}(c)&\le C(c)\le\alpha^{-1} C_{N,r}(c)+2r
                      &&(0\le c\le1).\label{ray}
\end{align}
For \(c=1\) one can replace \(2r\) by \(r\). The two ray
suprema can be restricted to \(0\le t\le c\), and the finite
one is a maximum.
\end{thm}

Since \(C_{N,r}(c)\ge1\), the relative factors are at most
\(\alpha^{-1}+2r\) and \(\alpha^{-1}+r\), respectively.
We first give three direct choices for \(k=1,\ j=2,\ c=1\)
without using the small example. For the last row take \(n=158\).
Since \(\sin(\pi/316)<22/(7\cdot316)<201/20201\),
take \(r=201/20201\) and
\(\alpha=20200/20201=\sqrt{1-r^2}\).
Then \(\alpha^{-1}+r\le(1+r)/\alpha=101/100\), giving order 318.
For comparison the second row permits \(n=80,\ r=1/101,
\alpha=1-r^2\), giving order 322. Indeed for \(x=\pi/320\)
one has \(\tan x\le x/(1-x^2/2)<1/101\). The first row
with the simpler bound \(\tan a\le 2/n\) permits \(n=200\),
\(r=1/100\), giving order 802. The three norm caps in this
order are \(20201/201,101,100\). These are sufficient sizes.

More generally, the first row with \(r=2/n\) gives the factor
\(1+4/n\) simultaneously on all rays. For a fixed \(z\ne0\)
the factor in \eqref{pointwise} tends to one. In particular
the supremum over unrestricted finite matrices equals \(E(z)\).
The same conclusion holds at zero by \eqref{scalar}.
For the constraint \(s_{k+1}(D)=d>0\), the answer is \(dE(dz)\)
and the corresponding norm cap is \(d/r\).

\subsection{Relation to previous work}
Aleksandrov and Peller \cite[Section~11]{AP} studied estimates
in terms of spectral cardinality and dimension. Herrera
\cite[Lemmas~5.3--5.4]{H} reduced norm inequalities to rational
kernels. Lazarevi\'c \cite[Proposition~6.2]{L} reduced a weak
majorization problem to a family of inequalities for matrices
of all orders. The partial sums in this problem are treated
in \cite{RH}. The present question prescribes a single input
value and allows all earlier ones to vary. A partial-sum
bound does not control those earlier values. Our estimates
specify the matrix order and a norm cap for a given tolerance.

CGI~62 \cite{RC} gives a uniform bound for individual singular
values and determines the optimal factor from the third index
onward. CGI~65 \cite[Theorem~1.1]{RT} studies the small-parameter
asymptotics for \(j=k+m\) and \(m\le k<2m\).
Here we give dimension bounds uniform over the entire ray.
Lemma~\ref{lem:outside} includes the quadratic-form argument from
the counting problem in \cite{RC} for the range needed here.
The finite reduction is independent of both results. We use the
upper bound of \cite{RC} in the first comparison of
Section~\ref{sec:opening}.

Block tridiagonal localization occurs, for example, in the
work of Hastings \cite[Lemma~2 in the preprint]{Hast}. The condenser
quasicentral modulus of Voiculescu \cite{V} uses positive
contractions fixed on prescribed spaces and measures commutators.
Here we use two operators, a cutoff and a modified compression.
The error in their intertwining relation must be controlled by
the defect of the cutoff. This particular condition allows
factorization through \(D\) and two identities. It also defines
the scope of the sharp constant in Section~\ref{sec:sharp}.
Section~\ref{sec:continuous} treats functions with a finite
limit at infinity.

\section{Preserving the input threshold}\label{sec:transfer}

Let \(\calP_L\subset\Hil_L,\ \calP_R\subset\Hil_R\) be finite
dimensional. Let \(K_L,K_R\) be positive contractions supported
on the respective subspaces. We usually write
\(K_L:\calP_L\to\Hil_L\) and \(K_R:\calP_R\to\Hil_R\)
for their restrictions. Let \(X':\calP_R\to\calP_L\) be a
contraction. For \(0<\alpha\le1\) define the two defects
\[
 C_L=K_LX'-\alpha XK_R,\qquad
 C_R=K_RX'^*-\alpha X^*K_L .
\]
We require
\begin{equation}\label{defects}
 C_L^*C_L\le r^2(I-K_R^*K_R),\qquad
 C_R^*C_R\le r^2(I-K_L^*K_L).
\end{equation}
Thus \(C_L\) vanishes wherever \(K_R\) fixes a vector, and
similarly for \(C_R\). We first give the consequence of these
two inequalities and then construct the three contractions.

Write \(R_A=(I+rA)^{-1}\), \(A_r=AR_A\) and use corresponding
notation for \(B\). Define
\[
 A'=K_L^*A_rK_L,\qquad B'=K_R^*B_rK_R,\qquad D'=A'X'-X'B'.
\]
These positive matrices \(A',B'\) have norms at most \(1/r\).
The resolvent identity gives
\begin{equation}\label{damped}
 D_r=A_rX-XB_r=R_A D R_B,\qquad
 (I+zA_r)^{-1}D_r(I+zB_r)^{-1}=Y_{z+r}.
\end{equation}

\begin{lem}\label{lem:input}
Under \eqref{defects}, for every \(i\ge1\),
\[
 s_i(D')\le\max\{\alpha s_i(D),1\}.
\]
\end{lem}
\begin{proof}
Expanding the two products using the defects gives
\[
 D'=\alpha K_L^*D_rK_R+K_L^*A_rC_L-C_R^*B_rK_R .
\]
The column operators
\[
 L=\begin{pmatrix}R_AK_L\\rA_rK_L\\C_R/r\end{pmatrix},
 \qquad
 T=\begin{pmatrix}R_BK_R\\C_L/r\\-rB_rK_R\end{pmatrix}
\]
are contractions. Indeed \(R_A+rA_r=I\), both summands are
commuting positive operators, and
\(R_A^2+r^2A_r^2\le I\). Apply \eqref{defects} to the last
row of \(L\) and the middle row of \(T\). Now
\begin{equation}\label{factor}
 D'=L^*(\alpha D\oplus I_{\Hil_L}\oplus I_{\Hil_R})T .
\end{equation}
Approximate the first summand by an operator of rank less than
\(i\) and put zero on the two other summands.
\end{proof}

In particular the number of input values strictly above \(b\)
cannot increase for any \(b\ge1\). Under our normalization
\(s_{k+1}(D')\le1\). Adjoining \(k+1\) copies of the scalar
triple \((A,B,X)=(1,0,1)\) restores \(s_{k+1}=1\).
The norm cap is unchanged since \(r\le1\), and no output
approximation number decreases.

\subsection{Preserving selected outputs}
Let \(U:\C^q\to\Hil_L,\ V:\C^q\to\Hil_R\) be isometries.
Set
\begin{equation}\label{trial}
 W=(I+\bar z A_r)^{-1}U,\qquad Z=(I+zB_r)^{-1}V .
\end{equation}
Require \(K_L,K_R\) to fix the ranges of \(W,Z\), respectively.
We identify these columns with their coordinates in
\(\calP_L,\calP_R\). Then \(C_R W=C_L Z=0\), and hence
\[
 W^*D'Z=\alpha W^*D_rZ=\alpha U^*Y_{z+r}V .
\]
Also
\[
 U'=(I+\bar z A')W=K_L^*U,\qquad
 V'=(I+zB')Z=K_R^*V
\]
are contractions. For the output \(Y'_z\) of the new triple,
\begin{equation}\label{matrixelement}
       U'^*Y'_zV'=\alpha U^*Y_{z+r}V .
\end{equation}
This identity keeps a whole matrix of pairings. In particular,
\(s_i(Y'_z)\ge\alpha s_i(U^*Y_{z+r}V)\).

Here is the choice of frames for an arbitrary bounded operator
\(Y\). For \(\delta>0\) and each \(i\le j\) with
\(s_i(Y)>\delta\), the subspace
\[
 1_{(s_i(Y)-\delta,\infty)}(|Y|)\Hil_R
\]
has dimension at least \(i\). Otherwise spectral truncation
gives an approximation of rank less than \(i\) and error strictly
below \(s_i(Y)\). The subspaces increase with \(i\). Choose a
unit vector in each orthogonal to all preceding choices, and
let \(V\) consist of the resulting \(q\le j\) columns. Choose
\(U\) with range \(\operatorname{ran}(YV)\), which has dimension
\(q\) since the final subspace is bounded away from the kernel.
On the span of the first \(i\) columns, \(Y\) is bounded below
by \(s_i(Y)-\delta\). The matrix min--max principle gives
\[
 s_i(U^*YV)\ge s_i(Y)-\delta \quad (1\le i\le j).
\]
If \(q=0\) no columns are necessary. This argument also covers
noncompact \(Y\).

Apply the construction simultaneously at finitely many parameters
\(z_\nu\), using \(Y=Y_{z_\nu+r}\) with target indices \(j_\nu\)
and the same \(D\). The two sums of trial spaces in \eqref{trial}
have dimensions at most \(\sum_\nu j_\nu\) each. If
\eqref{defects} holds for these spaces, after padding and
restoring the input equation the resulting triple satisfies
\[
  s_i(Y'_{z_\nu})\ge
       \alpha\big(s_i(Y_{z_\nu+r})-\delta\big)
        \quad(1\le i\le j_\nu).
\]
A uniform dimension bound allows passage to a convergent subsequence
as \(\delta\downarrow0\) under \eqref{caps}. Thus all these
inequalities hold simultaneously with \(\delta=0\), for one
finite triple. The dimension bounds below use
\(j=\sum_\nu j_\nu\) in this extension.

\section{Two short constructions}\label{sec:short}

We first prove the second and third rows of \eqref{table}.
Both use a self-adjoint contraction \(H\). For a finite-dimensional
trial space \(\calL\), take
\[
 \calP_i=\sum_{v=0}^{i}H^v\calL,\qquad
 \calV_i=\calP_i\ominus\calP_{i-1},\qquad
 \calP_{-1}=\{0\}.
\]
Each layer \(\calV_i\) has dimension at most \(\dim\calL\).
Since \(H\calP_i\subset\calP_{i+1}\) and \(H=H^*\), the
matrix in the layers is block tridiagonal. Put
\(\calP=\calP_{n-1}\), let \(P\) be its projection, and set
\(G=PH|_{\calP}\). Write \(J\) for the layer sign, equal to
\((-1)^iI\) on \(\calV_i\). This notation applies also on
\(\calP_n\), where the extra layer records the part leaving
\(\calP\). On either space write \(H_{\off}\) for the
off-diagonal part of the corresponding compression. Then
\begin{equation}\label{off}
 \norm{H_{\off}}\le
 \begin{cases}
 1/2,&0\le H\le I,\\
 1,&-I\le H\le I.
 \end{cases}
\end{equation}
Indeed, on \(\calP\) the off-diagonal part is
\((G-JGJ)/2\), and the same identity holds on the larger space.

On layer \(i<n\) take \(K_i=\cos(ia)I,\ S_i=\sin(ia)I\).
Thus \(K\) fixes \(\calL\) and \(S^2=I-K^*K\).
For a positive number \(\alpha\) put
\begin{equation}\label{modified}
 H'=\alpha G_{\rm diag}+\alpha\sec a\, G_{\off},\qquad
 C=KH'-\alpha H K .
\end{equation}
The diagonal blocks of \(C\) vanish. On column \(i\) its
two possible nonzero blocks are
\begin{equation}\label{edges}
 C_{i-1,i}=\alpha\tan a\, H_{i-1,i}S_i,\qquad
 C_{i+1,i}=-\alpha\tan a\, H_{i+1,i}S_i .
\end{equation}
These identities follow from the addition formulas for cosine.
At the last edge \(\tan a\sin((n-1)a)=\cos((n-1)a)\),
so the second formula includes row \(n\). Conjugation by
the diagonal unitary with values \(\ii^i\) on layer \(i\)
turns the signed off-diagonal array into \(\ii H_{\off}\)
up to an overall sign. One can add the last column before
conjugating and then restrict back to \(\calP\). Consequently
\begin{equation}\label{edgeineq}
 C^*C\le (\alpha\tan a)^2\|H_{\off}\|^2(I-K^*K)
\end{equation}
using the norm on \(\calP_n\).

\subsection{A common space}
Extend the two spaces by zero summands so the partial isometry
in the polar decomposition of \(X\) extends to a unitary between
them. One may add to each space an infinite-dimensional space
of dimension at least both original dimensions. Identifying
the two sides by this unitary gives \(X=H\), \(0\le H\le I\),
without changing any approximation numbers. Use for \(\calL\)
the sum of the two trial spaces in \eqref{trial}, of dimension
at most \(2j\). Set \(K_L=K_R=K,\ X'=H'\).

With \(p=\tan(a/2)\) choose \(\alpha=1-p^2\).
Since \(\alpha\sec a=1+p^2\), formula \eqref{modified} becomes
\begin{equation}\label{reflected}
                 H'=G-p^2JGJ .
\end{equation}
In particular \(-p^2 I\le H'\le I\). Both defects are \(C\),
and \(\alpha\tan a=2p\). Equations \eqref{off} and
\eqref{edgeineq} give \eqref{defects} with \(r\ge p\).
Scaling \(H'\) and \(\alpha\) together allows every smaller
positive \(\alpha\). The dimension before the scalar summands
is at most \(2nj\).

\subsection{Keeping the spaces separate}
Instead use
\[
       H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}
       \quad\text{on }\Hil_L\oplus\Hil_R
\]
and let \(\calL\) be the direct sum of the left and right trial
spaces. Each \(\calP_i\) and each \(\calV_i\) splits into its
two coordinate spaces. In fact \(H\) interchanges the two sides,
so the projection of \(H^i\calL\) onto either side has dimension
at most \(j\). The same bound holds on each side of \(\calV_i\),
and the retained dimension on each side is at most \(nj\).

For \(\alpha=\cos a\), the operator in \eqref{modified} is
\[
 H'=\frac{1+\cos a}{2}\,G-\frac{1-\cos a}{2}\,JGJ.
\]
It is a self-adjoint contraction, as a convex combination of
\(G\) and \(-JGJ\). It still interchanges the two sides since
the layer sign preserves each side. Write its upper right block
as \(X'\). The diagonal blocks of \(K\) are \(K_L,K_R\).
The two off-diagonal blocks of \(C\) are precisely \(C_L,C_R\).
Thus \eqref{edgeineq} gives \eqref{defects} with \(r\ge\sin a\).
Scaling again covers all smaller positive factors.

\section{Preserving the full shifted output}\label{sec:full}

In the common space \(0\le H\le I\), we now take \(\alpha=1\).
Choose angles
\[
 0=\theta_0<\theta_1<\cdots<\theta_n=\pi/2,\qquad
 b_i=\theta_{i+1}-\theta_i,\qquad
 b_0\le\cdots\le b_{n-1}\le\pi/4 .
\]
Write \(K_i=\cos\theta_i\,I,\ S_i=\sin\theta_i\,I\) on the
retained layers. Let
\[
 f_0=1,\qquad f_{i+1}=(f_i\cos b_i)^{-1},\qquad
 F|_{\calV_i}=f_i I,\qquad H'=I-F(I-G)F .
\]
Induction gives \(1\le f_{i+1}\le\sec b_i\le\sqrt2\),
so \(-I\le H'\le I\). Since \(f_if_{i+1}=\sec b_i\),
the same cancellation as in \eqref{edges} gives
\(KH'-HK=ZS\) with
\begin{align}
 Z_{i-1,i}&=\tan b_{i-1}\,H_{i-1,i},&
 Z_{i+1,i}&=-\tan b_i\,H_{i+1,i},\notag\\
 Z_{ii}&=-e_i(I-H_{ii}),&
 e_i&=(f_i^2-1)\cot\theta_i\quad(i\ge1),\quad e_0=0 .
 \label{variable}
\end{align}
Indeed the diagonal of \(KH'-HK\) is
\(-(f_i^2-1)\cos\theta_i(I-H_{ii})\). For the last
row use \(b_{n-1}=\pi/2-\theta_{n-1}\). Adjoin the last column
of \(Z\) with the corresponding off-diagonal entry and zero
diagonal. In \eqref{defects} we may take any \(r\ge\norm Z\).

\subsection{Equal angles}
For \(b_i=a\), the even layers have \(f_i=1\) and the odd layers
\(f_i=\sec a\). Thus \(e_i=0\) on even layers,
\(0\le e_i\le\tan a\) on odd ones. Group the layers of
\(\calP_n\) by parity. With \(P_n\) the projection onto \(\calP_n\), write
\[
 P_n H|_{\calP_n}=
 \begin{pmatrix}A_1&B_1\\B_1^*&C_1\end{pmatrix}.
\]
After the phase change of Section~\ref{sec:short},
\(Z/\tan a\) has the form
\[
 \begin{pmatrix}0&\ii B_1\\ \ii B_1^*&-L(I-C_1)\end{pmatrix},
\]
where \(0\le L\le I\) is scalar on each odd layer and commutes
with \(C_1\). Squaring the positive contraction gives
\(B_1^*B_1\le C_1(I-C_1)\). Put \(V=\sqrt{C_1(I-C_1)}\).
The map \(Vy\mapsto B_1y\), extended by zero, is a contraction
\(J_1\). Hence the displayed matrix is obtained by multiplying
the same matrix with both \(B_1,B_1^*\) replaced by \(V\)
on the left by \(\diag(J_1,I)\) and on the right by its adjoint.

At a joint spectral point \(x,l\) of \(C_1,L\), taking absolute
values of the coordinates bounds the resulting norm by that of
\[
   \begin{pmatrix}0&\sqrt{x(1-x)}\\
             \sqrt{x(1-x)}&1-x\end{pmatrix}.
\]
The latter has nonnegative trace and largest eigenvalue at most
one. Indeed subtracting it from the identity gives first
leading minor one and determinant \(x^2\). This proves \(\norm Z\le\tan a\), giving the first
row of \eqref{table}. Convexity of tangent on \([0,\pi/4]\)
gives \(\tan a\le 2/n\).

\subsection{Variable angles}
If \(b_i\le b\) for all \(i\), the off-diagonal part of \(Z\)
has norm at most \(\tfrac12\tan b\). After the same phase
change, divide by \(\ii\tan b\). The result is \(H_{\off}\)
with each adjacent pair multiplied by \(\tan b_i/\tan b\).
To see that these multipliers are contractive, take independent
random signs with the indicated means, start with sign one on
layer zero and form successive products along the layers.
Average the conjugations by the resulting diagonal unitaries
and apply \eqref{off}. Thus
\begin{equation}\label{variablebound}
 \norm Z\le\tfrac12\tan b+\max_{1\le i<n}e_i .
\end{equation}

For \(n\ge3\) let \(h=\lceil\sqrt n\rceil\) and set
\begin{equation}\label{taper}
 b=\frac{\pi}{2(n-(h-1)/2)},\qquad
 b_{i-1}=b\min(i/h,1)\quad(1\le i\le n).
\end{equation}
The angles sum to \(\pi/2\) and \(b<\pi/4\).
For \(1\le i\le h\), \(\theta_i=bi(i+1)/(2h)\), and
\(b_{i-1}^2/\theta_i\le2b/h\). The last estimate persists as
\(i\) increases. Monotonicity of \(\tan x/x\) now gives
\[
 e_i\le\frac{\tan^2 b_{i-1}}{\theta_i}
     \le\frac{2\tan^2 b}{hb}.
\]
In the first row one may therefore use
\begin{equation}\label{rstar}
 r_*(n)=\min\left\{\tan a,\frac{\tan b}{2}
                          +\frac{2\tan^2 b}{hb}\right\}
       =\frac{\pi}{4n}\big(1+O(n^{-1/2})\big)
\end{equation}
in place of \(r_0\), choosing the better of the two constructions.

\section{Pointwise and uniform estimates}\label{sec:ray}

All three rows now give \eqref{shifted} by
Section~\ref{sec:transfer} and the definition of \(E\), including
when its supremum is unattained. For \(z\ne0\),
\[
 Y_z=\{I+rA(I+zA)^{-1}\}\,Y_{z+r}\,\{I+rB(I+zB)^{-1}\}.
\]
Both flanking factors have norm at most \(1+r/|z|\), proving
\eqref{pointwise}. To get uniformity in the entire ray, we
first delimit a bounded interval of parameters.

\begin{lem}\label{lem:outside}
For \(t\ge c\) one has
\(M_{N,r}(z_t)=E(z_t)=1/\lambda(t)\).
\end{lem}
\begin{proof}
It suffices to treat \(t>0\). Use the real part of the inner
product in the following quadratic forms, so all the pairings denoted
by angle brackets in this proof are real. Write
\[
 N_0=A\oplus B,\quad J=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},
 \quad T=N_0J-JN_0=\begin{pmatrix}0&D\\D^*&0\end{pmatrix}.
\]
Put \(\lambda=\lambda(t)\) and
\[
 h=\lambda^{-1},\quad b=\frac{1-h}{1+h},\quad
 p=hct,\quad q=ht^2,\qquad R=|I+z_t N_0|.
\]
If \(s_j(Y_{z_t})>h\), then \(T-hR^2\) has a positive subspace
of complex dimension at least \(k+1\). In fact the off-diagonal
block of \(R^{-1}TR^{-1}\) has the approximation numbers of
\(Y_{z_t}\), by removing two unitary phases. The positive
spectral part of a self-adjoint dilation has the nonzero positive
spectrum of the modulus, with multiplicity, by polar decomposition.
Now apply congruence by \(R\). Likewise the spectral subspace
of \(T\) above one has dimension at most \(k\). Since \(I-bJ\)
is invertible, there is a unit \(u\) with
\(\ip{Tu}{u}\le1\) for which \(e=(I-bJ)u\) belongs to the
positive subspace of \(T-hR^2\).

Let \(v=Ju,\ M=N_0e,\ x=\ip{M}{u},\ y=\ip{M}{v}\)
and \(s=\norm v^2\). Here \(s>0\), since \(v=0\) gives
\(\ip{Te}{e}=0\). With \(w=\ip{N_0v}{v}\), positivity of \(N_0\)
gives
\[
 y+bw\le1/2,\qquad x-by\ge0,\qquad y^2\le(x-by)w .
\]
Therefore \((2x+b)y\le x\). If \(x\le-b/2\) then
\(y\le x/b<0\), a contradiction. Thus \(y\le x/(2x+b)\).

Use \(Je=v-bJ^2u\), complete the square in \(M\), and project
\(M+(b/q)J^2u\) onto the real span of \(u,v\). These vectors
are orthogonal, \(J^2u\) has components \(-s,0\) along
\(u,v/\sqrt{s}\), and \(\norm{J^2u}^2\le s\). This gives
\begin{align*}
 0&>h\norm{R\,e}^2-\ip{Te}{e}\\
 &\ge h(1+b^2s)+2p(x-by)+q(x^2+y^2/s)
                -2y-2bsx-b^2s(1-s)/q .
\end{align*}
Set \(x_0=(1-b)/2\) and
\(\Delta=\lambda^2(\lambda-1)^2-t^2(\lambda^2-1)-t^4\).
Using \(2p=1/h-h-q\), the last line equals
\begin{align*}
 &\frac{h^3\Delta}{t^2(1+h)^2}(s-1)
     +(2+2pb-q(1-b))\{x_0+b(x-x_0)-y\}\\
 &\qquad +q\{x-x_0-b(s-1)/q\}^2+q(y-x_0s)^2/s .
\end{align*}
Here \(q(1-b)=2h^2t^2/(1+h)<2\), and the first braces have
lower bound \(2b(x-x_0)^2/(2x+b)\).
For \(c=0\), substituting \(\lambda-1=t^2/(\lambda+1)\)
gives \(\Delta<0\). For \(c>0\) put \(v_0=t/c\ge1\).
Then \(\lambda\le1+v_0\), whence
\[
 \frac{\Delta}{c^4v_0^2}=
  \left(\frac{\lambda(2+v_0)}{1+\lambda}\right)^2
       -2v_0(1+v_0)\le(1+v_0)(1-v_0)\le0 .
\]
Since \(s\le1\), all terms are nonnegative, a contradiction.
The scalar lower bound \eqref{scalar} completes the proof.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
For \(0<t<c\) put \(w=\max\{t-r/c,0\}\).
When \(w>0\), \(z_w+r\) has the same real part as \(z_t\)
and a smaller or equal imaginary part. Therefore
\(\abs{1+(z_w+r)x}\le\abs{1+z_t x}\) for every \(x\ge0\).
Factoring the two resolvents gives
\(E(z_t)\le E(z_w+r)\le M_{N,r}(z_w)/\alpha\).
When \(w=0\) use \(E(z_t)\le1=M_{N,r}(0)\).
On \([0,c]\), \(\lambda'(t)=(c+t)/\lambda(t)\le2c\).
In both cases \(\lambda(w)E(z_t)\le C_{N,r}(c)/\alpha\).
Using \(E(z_t)\le1\) for the remaining term gives
\[
 \lambda(t)E(z_t)
 =\lambda(w)E(z_t)+(\lambda(t)-\lambda(w))E(z_t)
 \le \alpha^{-1}C_{N,r}(c)+2r .
\]
For \(c=1\) the derivative of \(\lambda\) is one, so the last
term is at most \(r\). Apply Lemma~\ref{lem:outside}
on the rest of the ray. Compactness in the matrix entries and
\(t\in[0,c]\) gives the finite maximum.
\end{proof}

\newpage
\subsection{A certificate with a common norm cap}\label{sec:small}

The additive error in \eqref{ray} lets a small example reduce
the size of the finite test. Put \(r_c=1/100\).

\begin{cor}\label{cor:316}
Suppose \(k\ge1\) and \(k+1\le j\le2k\). For \(N=157j+k+1\),
\[
 \frac{1011}{1000}<C_{N,r_c}(1)\le C(1)
                <\frac{101}{100} C_{N,r_c}(1).
\]
In particular \(k=1,\ j=2\) gives \(N=316\).
\end{cor}
\begin{proof}
Start with the unnormalized triple
\[
 A_0=\diag(100,3/4,0),\qquad B_0=\diag(0,2),\qquad
 X=\frac1{20}\begin{pmatrix}
   6&6\sqrt3\\19&-\sqrt3\\-\sqrt3&17
 \end{pmatrix}.
\]
One has \(X^*X=I\). Write \(D_0=A_0X-XB_0\) and
\(Z=(I+A_0/10)^{-1}D_0(I+B_0/10)^{-1}\).
For \(G(T,b)=T^*T-b^2I\), direct multiplication gives
\[
\begin{array}{cccc}
\toprule
 T & b & G(T,b)_{11} &\det G(T,b)\\ \midrule
 D_0&1&5756849/6400&126885453/640000\\
 D_0&257/250&3597803489/4000000&-42334983711/250000000000\\
 Z&377/400&250182780959/35796640000&597199653784601/51547161600000000\\
\bottomrule
\end{array}
\]
Thus \(1<d=s_2(D_0)<257/250\) and \(s_2(Z)>377/400\).
Use \(A=A_0/d,\ B=B_0/d,\ t=d/10\). The input now has
second value one, the norms are below 100 and
\[
 (1+t)s_2(Y_t)=(1/d+1/10)s_2(Z)>
    \frac{1039389}{1028000}>\frac{1011}{1000}.
\]
Take \(k\) copies in direct sum. The \((k+1)\)-st input value
is one and the estimate holds for every output through \(2k\).
The example fits since \(N\ge3k\).

Use the last row of \eqref{table} with
\[
 n=157,\qquad r=199/19801,\qquad \alpha=19800/19801.
\]
Indeed \(r^2+\alpha^2=1\) and
\(\sin(\pi/314)<22/(7\cdot314)<r\). Since \(r>r_c\),
\(C_{N,r}(1)\le C_{N,r_c}(1)\). The additive estimate gives
\[
 \frac{C(1)}{C_{N,r_c}(1)}
   <\alpha^{-1}+\frac{1000r}{1011}
   =\frac{133444225537}{132124152600}<\frac{101}{100}.
\]
\end{proof}

For \(k=1,\ j=2\) the same norm cap also works in the second
row with \(n=80,\ r=r_c,\ \alpha=1-101^{-2}\).
The ratio is below \(10201/10200+10/1011<101/100\).
The first row takes \(n=200,\ r=r_c\). Thus orders
802, 322 and 316 suffice in the three constructions, respectively.
No minimality of these sizes is asserted.

\subsection{Two accuracies for the second singular value}\label{sec:opening}
Take \(k=1,\ j=2,\ c=1\), so \(C_2=C(1)\). We first refine the
calculation in Corollary~\ref{cor:316}. For each row let \(l,u\)
denote the two displayed rational endpoints.
\[
\begin{array}{@{}lcc@{}}
\toprule
T & l & u\\ \midrule
D_0 &1.02797642934555&1.02797642934556\\
Z   &0.94276722792277&0.94276722792278\\
\bottomrule
\end{array}
\]
Direct substitution gives \(G(T,l)_{11}>0\), \(\det G(T,l)>0\)
and \(\det G(T,u)<0\) in each row. Thus \(l<s_2(T)<u\).
The diagonal entries of \(T^*T\) and the squared modulus
of its off-diagonal entry are rational. The file
\texttt{anc/opening.py} checks these signs by rational
arithmetic. The intervals give
\[
 1.0113864939987<W=(1/d+1/10)s_2(Z)<1.0113864939988 .
\]
The upper bound in CGI~62 \cite[Theorem~1.3]{RC} applies to every
index, including the second. Its optimality assertion for individual
indices starts at the third. At \(t=0\) the normalized value is one.
Consequently
\[
 W\le C_2<1.020601493956998603<1.009112\,W .
\]

For the second row of the opening comparison set
\(r=1/1000,\ n=1571,\ \alpha=1-r^2\). Since
\[
 a=\frac{\pi}{3142}<\frac{355}{113\cdot3142}<r,\qquad
 \sin a<r,\qquad \cos a\ge1-a^2/2>\alpha ,
\]
the separate spaces construction in \eqref{table} applies with
\(N=2n+2=3144\). The finite maximum \(F=C_{3144,r}(1)\)
includes the example above, so \(F\ge W>1.011\). The real-axis
estimate of Theorem~\ref{thm:main} yields
\[
 1\le\frac{C_2}{F}\le\frac1\alpha+\frac rF
 <\frac{1000000}{999999}+\frac1{1011}<1.001.
\]
This second estimate uses only the lower bound on the example and
the compression theorem. Both comparisons concern the supremum over
all scales. Neither asserts minimality of the dimensions.

\subsection{Testing an algebraic threshold}
For algebraic parameters and rational \(r\), the finite problems
are semialgebraic. Use real and imaginary parts of the matrix
entries, positivity of \(A,B,I-X^*X\), and the two norm caps.
Introduce unitary diagonalizations of \(D^*D\) and \(Y^*Y\)
with nonincreasing diagonal entries. Fix the \((k+1)\)-st input
entry at one. The equation \((I+zA)Y(I+zB)=D\) is polynomial,
and so is the comparison of the \(j\)-th output entry with the
square of a nonnegative algebraic threshold. For the ray problem
allow \(0\le t\le c\) and multiply the output entry by
\(1+2ct+t^2\). Real quantifier elimination therefore gives
arbitrarily accurate enclosures for the finite maximum. The
bounds concern dimension and norm. They do not bound the time
needed for this elimination.

\section{The sharp cost on Krylov layers}\label{sec:sharp}

We now isolate the approximation problem used in the first row
of \eqref{table}. For a positive contraction \(H\) and a unit
vector \(u\), let
\[
 \calP=\operatorname{span}\{u,Hu,\ldots,H^{n-1}u\}.
\]
Consider all positive contractions \(K\) supported on \(\calP\)
with \(Ku=u\), and all self-adjoint contractions \(H'\) on
\(\calP\). Let \(r_n\) be the infimum of those \(r>0\) for
which, for every \(H,u\), one can choose \(K,H'\) satisfying
\begin{equation}\label{sharpcondition}
 C=KH'-HK,\qquad C^*C\le r^2(I-K^2)
\end{equation}
on \(\calP\). Neither operator has to be scalar on any layer.

\begin{thm}\label{thm:sharp}
One has
\[
                    \lim_{n\to\infty}nr_n=\frac{\pi}{4}.
\]
The limit is unchanged if only finite matrices \(H\) are tested.
The upper bound \eqref{rstar} holds also for \(n\) layers
generated by any finite-dimensional space \(\calL\), with \(K\)
fixing that space.
\end{thm}

\begin{proof}
Section~\ref{sec:full} proves the upper bound. Extend \(K,H'\)
by zero on the orthogonal complement of \(\calP\). Then \(C\)
vanishes there and
\[
 CK-KC^*=K^2H-HK^2 .
\]
For \(x(t)=\exp(\ii tH)u\) and \(g(t)=\norm{Kx(t)}^2\),
differentiation and \eqref{sharpcondition} yield
\[
 |g'(t)|\le2\|CKx(t)\|\le
  2r\sqrt{g(t)-\norm{K^2x(t)}^2}
       \le 2r\sqrt{g(t)(1-g(t))}.
\]
Since \(g(0)=1\), this proves the angle estimate
\begin{equation}\label{speed}
           \arccos\norm{Kx(t)}\le rt\qquad(t\ge0).
\end{equation}
Indeed the derivative of
\(\arccos\sqrt{(g+\delta)/(1+2\delta)}\) is bounded in modulus
by \(r\) for \(\delta>0\). Integrate and let \(\delta\downarrow0\).

We need a unitary orbit with small projection onto the first
\(n\) layers at time just beyond \(2n\). Krylov approximation
to unitary evolution has a substantial literature, including
the error estimates in \cite[Theorem~4 in the preprint]{HL}. Here we choose the
spectral measure to give a lower bound for every cutoff.
Fix \(\delta>0,\ 0<\tau<1\). On \([0,\pi]\) let \(H\) be
multiplication by \((1+\cos y)/2\), let \(u=1\), and use the
probability measure
\[
    [\tau+(1-\tau)\psi(y)]\dd y/\pi .
\]
Here \(\psi\) is nonnegative, smooth, of integral one against
\(\dd y/\pi\), with compact support in the region
\((1+\delta/2)\sin y>1+\delta/4\).
The space \(\calP\) consists of cosine polynomials of degree
less than \(n\).

Let \(t_n=(2+\delta)n\). For \(p\in\calP\) of weighted norm
one, the unweighted norm is at most \(\tau^{-1/2}\). In
\(\ip{x(t_n)}{p}\) the constant part of the density thus contributes
at most \(\sqrt\tau\) in modulus. The sum of absolute values of
the cosine coefficients of \(p\) is at most \(\sqrt{2n/\tau}\).
Apart from constant factors of modulus one, the other integrals
have amplitude \(\psi\) and phases
\[
 n\left((1+\delta/2)\cos y\pm (l/n)y\right),\qquad 0\le l<n .
\]
On the support the derivatives of the phases divided by \(n\)
have modulus at least \(\delta/4\), and the second derivatives
after this division are bounded uniformly. Integration by parts
once gives a bound \(C_{\delta,\psi}/n\) for each integral.
Taking a supremum over \(p\) yields
\[
 \norm{Kx(t_n)}\le\norm{P x(t_n)}
       \le\sqrt\tau+C_{\delta,\psi}\sqrt{2/(n\tau)} .
\]
By \eqref{speed}, \(\liminf nr_n\ge
\arccos(\sqrt\tau)/(2+\delta)\). Let \(\tau\downarrow0\)
and then \(\delta\downarrow0\).

For each fixed \(n\) approximate the measure by finite probability
measures in the integrals for the Gram matrix of the cosine
basis and its pairings with \(x(t_n)\). That matrix is positive
definite since the density is bounded below. The projection
norm squared is the quadratic form of the inverse Gram matrix
on the vector of pairings, hence is continuous in these data.
The approximation can make the change in norm smaller than
\(1/n\). This proves the same lower bound with finite spectra.
\end{proof}

\subsection{A rank obstruction without prescribed layers}

The leading constant in Theorem~\ref{thm:sharp} concerns a
specific choice of supporting space. The next result allows
arbitrary supporting spaces. It uses the same defect inequality.

\begin{prop}\label{prop:rank}
Fix \(0<\alpha\le1,\ r>0\) and \(d\ge1\). Suppose that for
every finite positive contraction \(H\) and every \(d\)-dimensional
subspace one can find a positive contraction \(K\) of rank at
most \(N\) fixing that subspace and a self-adjoint contraction
\(H'\) with
\[
 C=KH'-\alpha HK,\qquad C^*C\le r^2(I-K^2).
\]
Then
\[
                         N\ge d\left(1+\frac{\alpha}{\pi r}\right).
\]
\end{prop}

\begin{proof}
The identity now reads
\(CK-KC^*=\alpha(K^2H-HK^2)\).
Since \((CK)^*CK\le r^2(K^2-K^4)\), the positive eigenvalues
\(a_i\) of \(K\) give
\[
 \alpha\norm{K^2H-HK^2}_1
    \le2\norm{CK}_1
    \le2r\sum_i a_i\sqrt{1-a_i^2}
    \le r(N-d).
\]
The subscript one denotes trace norm. At least \(d\) eigenvalues
equal one and contribute zero.

For an integer \(l\ge2\) put
\[
 H_0=\diag(1/l,2/l,\ldots,1),\qquad
 u_0=l^{-1/2}(1,\ldots,1)^{\mathsf t},\qquad
 V_{ab}=\begin{cases}
  1/(\pi(a-b)),&a\ne b,\\
  0,&a=b.
 \end{cases}
\]
The matrix \(V\) is contractive. Its entries are the compression
of multiplication by \(\ii(\pi-x)/\pi\) on
\(L^2([0,2\pi],\dd x/(2\pi))\) to
\(\ee^{\ii ax},\ 1\le a\le l\), by integration by parts.
Directly \(H_0 V-VH_0=(u_0u_0^*-I/l)/\pi\). Take
\(H=H_0\otimes I_d\) and prescribe \(u_0\otimes\C^d\).
Cyclicity of the trace gives
\[
 \frac{r(N-d)}{\alpha}\ge
 \tr\big((K^2H-HK^2)(V\otimes I_d)\big)
   =\frac{d-\tr(K^2)/l}{\pi}
   \ge\frac{d-N/l}{\pi}.
\]
Let \(l\to\infty\).
\end{proof}

The proposition gives the order \(d/r\) for this class of
cutoffs as \(r\downarrow0\) with fixed \(\alpha>0\), in view
of \eqref{rstar}. Neither lower bound here is a necessary
dimension for maximizing \(s_j(Y_z)\) by other means.

\section{Continuous functions and rational tests}\label{sec:continuous}

Let \(f:[0,\infty)\to\R\) be continuous with a finite limit at
infinity. Write \(\calE_f\) for the supremum of
\(s_j(f(A)X-Xf(B))\) under the same condition \(s_{k+1}(D)=1\).
Let \(\calM_{N,r}(f)\) be its finite version under \eqref{caps}.
Write \(\osc F=\sup F-\inf F\), and denote by \(e_d(f)\)
the infimum of \(\norm{f-R}_\infty\) over bounded real rational
functions \(R\) on the half-line, with numerator and denominator
of degree at most \(d\) and no pole there.

\begin{thm}\label{thm:continuous}
Let \(n\ge2,\ d\ge1,\ N=2ndj+k+1\), and
\(\tan(\pi/(2n))\le r\le1\). The lower endpoint for \(r\)
may be replaced by \eqref{rstar} when \(n\ge3\). Then
\[
 0\le\calE_f-\calM_{N,r}(f)
   \le\osc(f-f\circ g_r)+4e_d(f).
\]
In particular the difference tends to zero for \(r=2/n\)
as \(n,d\to\infty\).
\end{thm}

\begin{proof}
Use the common space with \(X=H\). We need an exact rational
identity for the modified compression. The moment argument
is related to rational Krylov exactness
\cite[Lemma~3.1 in the preprint]{G}. Here the two positive matrices are
compressed with the same contraction \(K\), and their
intertwining operator is changed at the same time.

For a nonconstant approximant subtract its limit at infinity,
which cancels in all commutators. Write the result as \(P/Q\)
with \(\deg P<b=\deg Q\le d\). Denote this strictly proper
function by \(R\) for the moment. For two isometries \(U,V\)
with at most \(j\) columns, require \(K\) to fix the columns of
\[
 W_i=A_r^iQ(A_r)^{-1}U,\qquad
 Z_i=B_r^iQ(B_r)^{-1}V,\qquad 0\le i<b .
\]
The number of trial columns is at most \(2dj\).
Use the full-output construction of Section~\ref{sec:full}.
For \(i<b\), \(A'W_i=K^*W_{i+1}\), where \(W_b\) is defined
by the same formula but need not be fixed. Since \(K^*W_i=W_i\)
for \(i<b\), iteration gives
\[
 Q(A')W_0=K^*U,\qquad P(A')W_0=R(A_r)U,\qquad
 R(A')K^*U=R(A_r)U .
\]
The columns of \(R(A_r)U\) lie in the fixed space because
\(\deg P<b\). The corresponding relations hold on the right.
Using \(KH'w=Hw\) for all fixed vectors \(w\), and taking
adjoints where necessary, gives
\begin{equation}\label{rational}
 (K^*U)^*\{R(A')H'-H'R(B')\}K^*V
       =U^*\{R(A_r)H-HR(B_r)\}V .
\end{equation}
This equality also holds after restoring the constant. For a
constant approximant both sides vanish. The proof keeps the
rational function as a whole, including repeated or nonreal
poles.

For any bounded real Borel function \(F\), subtracting its midrange shows
\(\norm{F(A)X-XF(B)}\le\osc F\). Approximation numbers are
1-Lipschitz in operator norm. Replace \(f\) first by \(f\circ g_r\)
and then by \(R\circ g_r\), now using the full approximant.
Choose frames as in Section~\ref{sec:transfer}, apply
\eqref{rational}, and replace \(R\) by \(f\) on the compressed
pair. Lemma~\ref{lem:input} and scalar padding preserve the
input constraint. Taking the frame error to zero, the losses sum
to at most
\[
 \osc(f-f\circ g_r)+2\osc(f-R)
 \le\osc(f-f\circ g_r)+4\norm{f-R}_\infty .
\]
Take the infimum over \(R\). In the coordinate \(y=x/(1+x)\),
\(g_r\) sends \(y\) to \(y/(1+ry)\). Uniform continuity on
\([0,1]\) gives the first limit. Polynomial approximation on
that interval gives \(e_d(f)\to0\).
\end{proof}

\begin{ex}[A bounded square root]
Take \(f(x)=\sqrt{x/(1+x)}\). In the same coordinate the
damping error \(\sqrt y\,(1-1/\sqrt{1+ry})\) increases from
zero to \(1-1/\sqrt{1+r}\le r/2\). For \(d\ge3\), Newman's
Theorem~A \cite{Newman} with order \(2d\) gives an even rational
approximation to \(|v|\) on \([-1,1]\) with error at most
\(3\exp(-\sqrt{2d})\). In his formula the numerator and
denominator are even polynomials of degree at most \(2d\).
Write them in \(v^2\) and substitute \(v^2=x/(1+x)\).
Clearing \((1+x)^d\) yields a type \((d,d)\) approximant.
Consequently for \(r=2/n\),
\[
 \calE_f-\calM_{2ndj+k+1,\,2/n}(f)
       \le n^{-1}+12\exp(-\sqrt{2d}).
\]
For \(0<\eps<1\) one may take \(n=\lceil2/\eps\rceil\) and
\(d=\lceil\tfrac12\log^2(24/\eps)\rceil\).
\end{ex}

The finite-limit assumption excludes unbounded powers. Also,
\eqref{factor} permits new input values at or below one, so it
does not directly preserve a prescribed rank for \(D\).

\section{Exact finite checks}\label{sec:checks}

The supplementary programs use Python and exact arithmetic in
SymPy. No numerical optimization enters the proofs.
The program \texttt{naive.py} checks the opening example for
\(2\le l\le23\). The program \texttt{identities.py} verifies
the adjacent-layer identities, the two-by-two determinant and
the square completion in Lemma~\ref{lem:outside} by clearing
denominators.

\subsection{Two noncommuting inputs}
The file \texttt{rational.py} specifies a rational ten-dimensional
example with five layers of dimension two, \(0<H<I\), and
\(AB\ne BA\). Take the first three layers, \(r=2/3\),
\(\alpha=1\), and let
\[
 \cos b_0=\cos b_1=45/53,\qquad \sin b_0=\sin b_1=28/53 .
\]
The last step to \(\pi/2\) is smaller. The code checks
\eqref{defects} directly by rational elimination, independently
of the nondecreasing steps in Section~\ref{sec:full}.
It also checks the two contractions in \eqref{factor}.
The input counts before padding are
\[
 \begin{array}{ccc}
 \toprule
 \text{Threshold}&\#\{i:s_i(D)>\text{threshold}\}
           &\#\{i:s_i(D')>\text{threshold}\}\\\midrule
 1&4&1\\
 4/3&4&1\\
 3/2&4&0\\\bottomrule
 \end{array}
\]
For \(z=(3+4\ii)/5\), put \(W(T)=I+(6/5)T+T^2\). With \(P_0\)
the two coordinate columns of the first layer and \(M=P_0^*LP_0\),
count positive eigenvalues of
\[
 M^*(P_0^*W(U)P_0)^{-1}M-25^{-2}P_0^*W(V)P_0 .
\]
For \((L,U,V)=(D_r,A_r,B_r)\) and \((D',A',B')\) both
counts are two. The count on the full six-dimensional output
is four. The same program checks a separate example of
\eqref{rational} with \(R(x)=(x+2)/(x^2+x+1)\). The two
matrix elements are both \(708543/40000000\).

\subsection{Constant steps}
For the third row of \eqref{table}, \texttt{cuts.py} uses
a rectangular four-by-five input and three retained layers
with \(r=3/5,\ \alpha=4/5\). It checks both defects, the
rectangular factorization and three test pairings, including
one on the imaginary axis. For the second row it uses
\(n=3,\ p=2-\sqrt3\). The computations lie in
\(\mathbb Q(\sqrt3)\) or its extension by \(\ii\).
The script also checks the three dimension estimates following
Theorem~\ref{thm:main}. The program \texttt{witness.py} checks
the determinants in Corollary~\ref{cor:316} both directly and
by using the two-row minors to evaluate \(\det(T^*T)\)
before the scalar shift. It verifies all four size
bounds at norm cap 100. None of these computations requires
an optimizer for the finite extremal problems.

\subsection*{Verification files}
The file \texttt{anc/README.txt} describes the five calculations
above and the additional check of the opening comparison. The
file \texttt{anc/opening.txt} records the output of
\texttt{anc/opening.py}. The other five checks are logged in
\texttt{anc/replay.txt}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He requested the opening comparison of the three-by-two example and the dimension bound of 3144, the references to papers 62 and 65 and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the two constant-step constructions with reduced output and the small matrix example. They also assisted with proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}